\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={No exact balance in Catalan posets},pdfauthor={Rishi Ulin}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}
\begin{center}
{\LARGE No exact balance in Catalan posets\par}
\medskip
{\large Rishi Ulin\par}
\end{center}

\begin{abstract}
Let $T$ be a uniformly random standard Young tableau of shape $(n,n)$.
We prove that two distinct cells $x,y$ satisfy $\mathbb{P}(T(x)<T(y))=1/2$
if and only if $n=2$ and $\{x,y\}=\{(1,2),(2,1)\}$. Thus the sorting
probability of the Catalan poset $[2]\times[n]$ is positive for every
$n\ge3$, answering a question of Chan, Pak and Panova. We give two
proofs. Both combine a moment bound for the height of a Dyck path
with a common divisor of the terms in a ballot sum. After a symmetry
reduction, a tie involving column $j$ in the bottom row would force
every prime divisor of $(n-j+2)\cdots(n+1)$ to be at most $4j$.
The first proof uses results on large prime factors and primes in
short intervals. The second is elementary and ends with a finite
calculation.
\end{abstract}

\section{Introduction}

Let $L$ be a uniformly random linear extension of a finite poset $P$
with at least two elements. Write $L(x)$ for the position of $x$ in $L$.
The \emph{sorting probability} of $P$ is
\[
 \delta(P)=\min_{x\ne y}\big|\PP(L(x)<L(y))-\PP(L(y)<L(x))\big|.
\]
A comparison splits the linear extensions into two classes. The largest
possible proportion in the smaller class is $(1-\delta(P))/2$, often
called the \emph{balance constant}. A pair is \emph{exactly balanced}
if the two classes have equal size.

For finite posets other than chains, Kahn and Saks~\cite{KS} proved
$\delta(P)\le5/11$. The classical $1/3$--$2/3$ problem asks for
$\delta(P)\le1/3$. Linial~\cite{Lin} proved this for width two and
Olson and Sagan~\cite[Theorems~3.8 and~4.1]{OS} for products of two
chains and for Young diagrams. For a computer-assisted proof of the
general case and a formal verification, see \cite{Prefixes} and \cite{ABCH}.

The \emph{Catalan poset} $P_n=[2]\times[n]$ has the coordinatewise order,
where $[n]=\{1,\ldots,n\}$. Its linear extensions are the standard Young
tableaux of shape $(n,n)$, fillings of two rows of length $n$ with
$1,\ldots,2n$ increasing to the right and downwards. In a discussion
of average entries, Pak~\cite{Pak} proposed looking for pairs whose
comparison probabilities tend to $1/2$. Aires and Kahn~\cite[Theorem~1.8]{AK}
proved that $\delta(P)\to0$ for growing skew Young diagrams of
bounded width at least two.

For $P_n$, the general estimate of Chan, Pak and Panova for large Young
diagrams~\cite[Theorem~1.3]{Large} gives $\delta(P_n)=O(n^{-1/2})$.
They sharpened this to $O(n^{-5/4})$ in \cite[Theorem~1]{CPP} and asked
in \cite[\S5.4]{CPP} whether $\delta(P_n)>0$ for every $n\ge3$.

\begin{theorem}\label{thm}
For every $n\ge3$, the Catalan poset $P_n$ has no exactly balanced pair.
For $n=2$, the unique exactly balanced pair is $\{(1,2),(2,1)\}$.
\end{theorem}

There are $C_n=\binom{2n}{n}/(n+1)$ tableaux, so $C_n\delta(P_n)$
is an integer. By Theorem~\ref{thm}, $\delta(P_n)\ge1/C_n$ for every
$n\ge3$. In particular, the initial zero in Chan's table of
$C_n\delta(P_n)$ for $2\le n\le1000$ (OEIS A335212~\cite{OEIS})
is the only zero in the entire sequence.
The conjectures in \cite[\S5.4, (5.3)--(5.4)]{CPP} concern much finer
asymptotic estimates.

\paragraph{Proof idea.}
Compare $(1,i)$ with $(2,j)$, where $j<i$. By symmetry we may assume
$t=i+j-1\le n$. In the Dyck path model the bottom cell comes first
exactly when at least $j$ down steps occur by time $t$. After clearing
denominators, every term in the probability of this event contains the
factor $(n+1)n\cdots(n-j+2)$. At a tie this product divides half the
common denominator. Each prime factor of the product is at most $t+1$,
while a moment bound gives $t<4j$.

For $j\ge8$, we find a forbidden prime near $n$ when $n\le5j-2$ and
use a theorem of Nair and Shorey otherwise. For smaller $j$, monotonicity
in $n$ locates the crossings of $1/2$. The elementary proof in
Section~\ref{elem} uses further divisibility properties of the ballot
numbers to bound both $j$ and $n$.

\section{A comparison at a fixed time}

All comparable pairs have deterministic order. Every incomparable
pair consists of $(1,i)$ and $(2,j)$ with $j<i$. Let $T$ be a uniform
tableau of shape $(n,n)$ and put
\[
 t=i+j-1,\qquad h=i-j+1=t-2j+2,\qquad
 p_n(t,j)=\PP\big(T(1,i)<T(2,j)\big),
\]
where $1\le j<i\le n$. Jaldevik and Snellman~\cite[Theorem~4.2 and \S4.4]{JS}
give comparison formulas for two-row shapes and study fixed-cell limits.
We use the lattice path description of Chan, Pak and Panova~\cite[p.~2
and Proposition~2]{CPP}. For the general correspondence in width two,
see Sah~\cite[\S2.1]{Sah}.

Read the entries in order, taking an up step for the top row and a down
step for the bottom row. This gives a bijection to Dyck paths, walks
from $0$ to $0$ of length $2n$ with steps $\pm1$ that stay nonnegative.
Indeed, the column condition says that every prefix has at least as many
up steps as down steps, and the order within each row is forced.

Exactly one of the $i$th up step and the $j$th down step has occurred by
time $t$. Thus the top cell comes first precisely when the number of up
steps is at least $i$. Writing $H_t$ for the height, we obtain
\[
 p_n(t,j)=\PP(T(2,j)>t)=\PP\big((t+H_t)/2\ge i\big)=\PP(H_t\ge h).
\]
The first equality also relates the problem to the distribution of
$T(2,j)$ computed for all two-row shapes by Pan, Qiu, Wang and
Wang~\cite[Theorem~5.7]{PQWW}.

Reversing the path and
changing all step signs sends $(i,j)$ to $(n+1-j,n+1-i)$ and $t$ to
$2n-t$, preserving $h$ and the comparison probability. Henceforth
$2j\le t\le n$.

For $0\le u\le s$ with $u\equiv s\pmod 2$, the number of nonnegative
walks from $0$ to $u$ in $s$ steps is given by the ballot formula
\cite[\S III.1]{Feller} (see also \cite[Lemma~6]{CPP})
\[
 B(s,u)=\binom{s}{(s-u)/2}-\binom{s}{(s-u)/2-1}
       =\frac{(u+1)s!}{\bigl((s-u)/2\bigr)!\,\bigl((s+u)/2+1\bigr)!}.
\]
The subtracted term counts walks hitting $-1$. Reversing the sign of
each step up to and including the first visit to $-1$ gives an
unrestricted walk ending at $u+2$. The inverse reflects the steps up
to and including the first visit to $+1$. We set invalid binomial
coefficients and other values of $B$ to zero. In particular $C_n=B(2n,0)=\binom{2n}{n}/(n+1)$.
Cutting at time $t$, then reversing the suffix and swapping its step
signs, gives
\begin{equation}\label{mass}
 \PP(H_t=u)=\frac{B(t,u)B(2n-t,u)}{C_n}.
\end{equation}
Summing the numerators over $0\le u\le t$ gives $C_n$ since each path
has exactly one height at time $t$.
For example, when $i=j+1$, the bottom cell comes first precisely when
$H_{2j}=0$. The two parts are then Dyck paths, so
$1-p_n(2j,j)=C_j C_{n-j}/C_n$, recovering
Jaldevik's formula~\cite[Theorem~3.4.3]{Jal}.

Write $\fall{x}{r}=x(x-1)\cdots(x-r+1)$, with $\fall{x}{0}=1$.
For $0\le d\le\lfloor t/2\rfloor$ and $u=t-2d$,
\begin{equation}\label{fac}
 \frac{B(2n-t,u)}{C_n}
 =(u+1)\frac{\fall{n}{t-d}\fall{n+1}{d}}{\fall{2n}{t}}.
\end{equation}

\begin{lemma}\label{cut}
For fixed $t,j$ with $2j\le t$, the probability $p_n(t,j)$ is strictly
increasing in $n\ge t$. If $p_n(t,j)=1/2$, then
$(t-2j)^2<12j-8$ and $t<4j$.
\end{lemma}
\begin{proof}
Set $s=2n-t$. On the support of $H_t$ the ratio
\[
 \frac{B(s+2,u)}{B(s,u)}=
 \frac{4(s+1)(s+2)}{(s+3)^2-(u+1)^2}
\]
is strictly increasing in $u$. Thus on increasing $n$ by one, every
mass in \eqref{mass} for $u\ge h$ is multiplied by a larger factor
than every mass for $u<h$. Both sets have positive mass, proving
strict increase.

By \eqref{fac}, the limiting mass at $u$ is $2^{-t}(u+1)B(t,u)$.
This is the law at time $t$ of the walk $Z$ in the discrete version
of Pitman's theorem~\cite[(3.3)--(3.4)]{Biane}. It starts at $0$ and
moves from $u$ to $u+1$ with probability $(u+2)/(2u+2)$ and to $u-1$
with probability $u/(2u+2)$. Indeed, the step probabilities along any nonnegative path
to $u$ telescope to $(u+1)/2^t$. The mean step from $u$ is $1/(u+1)$,
so the conditional mean increment of $(Z_t+1)^2$ is $3$. Consequently
$\E[(Z_t+1)^2]=3t+1$.

At a tie, strict increase gives $\PP(Z_t\ge h)>1/2$. Since $Z_t\ge0$,
\[
 3t+1>\frac{(h+1)^2+1}{2},\qquad\text{hence}\qquad
 (t-2j)^2<12j-8.
\]
Now $4j^2-(12j-8)=4(j-1)(j-2)\ge0$ for every positive integer $j$.
It follows that $t<4j$.
\end{proof}

\section{A divisibility condition}

Let $m=\lfloor t/2\rfloor$, $a=t-m$, and put
\[
 M=\fall{n+1}{j},\qquad Q=\prod_{k=1}^m(2n-2k+1).
\]
When the bottom cell comes first, at least $j$ down steps occur by
time $t$. Hence every term of the lower tail contains the factor $M$.

\begin{lemma}\label{div}
If $p_n(t,j)=1/2$, then $M\mid 2^{a-1}Q$. Consequently every prime
divisor of $M$ is at most $t+1$, and the interval
$(\max\{n-j+1,2n/3\},n]$ contains no prime.
\end{lemma}
\begin{proof}
The event $H_t<h$ corresponds to $j\le d\le m$ in \eqref{fac}.
The even factors of $\fall{2n}{t}$ multiply to $2^a\fall{n}{a}$.
Since $t-d\ge a$, cancellation in \eqref{mass} and \eqref{fac} gives
\begin{equation}\label{key}
 2^a Q\big(1-p_n(t,j)\big)
 =\sum_{d=j}^m (t-2d+1)B(t,t-2d)
       \fall{n-a}{m-d}\fall{n+1}{d}.
\end{equation}
The last factor in every summand is a multiple of $M$. At a tie the
left side is $2^{a-1}Q$.

Thus any odd prime dividing $M$ divides both $n+1-r$ and $2n-2k+1$
for some $0\le r<j$ and $1\le k\le m$. It divides their combination
\[
 2(n+1-r)-(2n-2k+1)=2k+1-2r,
\]
an odd integer of absolute value at most $2m+1\le t+1$, since $j\le m$.
This bound also holds for the prime $2$.

Finally, a prime $p$ in the given interval would divide $M$.
The interval is empty for $j=1$, so we may assume $n\ge2j\ge4$ and $p$ is odd.
As $t\le n$, every factor of $Q$ is odd and lies strictly between
$n$ and $2n$. The only possible multiple of $p$ there is $2p$, since
$p\le n$ and $3p>2n$. This contradicts $p\mid Q$.
\end{proof}

\section{A short proof using two results on primes}\label{short}
\subsection{Columns \texorpdfstring{$j\ge8$}{j at least 8}}
Suppose there is a tie. By Lemmas~\ref{cut} and~\ref{div}, every prime
divisor of $M$ is at most $t+1\le4j$. We use the result of Nair and
Shorey~\cite{NS}, as stated in \cite[\S2, (6)]{NS2}, that for integers
$k\ge8$ and $x>4k$, the product
$x(x+1)\cdots(x+k-1)$ has a prime divisor greater than $4.42k$.
All exceptions in their statement have $k\le7$.
Taking $k=j$ and $x=n-j+2$, the first factor of $M$,
we conclude that $n-j+2\le4j$. Thus
\[
 n\le5j-2\le6(j-1),\qquad n-j+1\le5n/6.
\]
Nagura's theorem~\cite[p.~180]{Nagura} gives a prime in $(x,6x/5)$
for every $x\ge25$. If $n\ge30$, take $x=5n/6$. The resulting prime
satisfies $5n/6<p<n$, contradicting Lemma~\ref{div}.
For $16\le n\le29$, the largest of $13,17,19,23,29$ at most $n$
is at least $n-6\ge n-j+2$ and exceeds $2n/3$, again a contradiction.
These cases suffice since $n\ge2j$.

\subsection{The remaining columns}

For $j=1$, the event is an initial run of $i$ up steps. For $n\ge3$,
\eqref{fac} gives
\[
 p_n(2,1)=\frac{3(n-1)}{4n-2},\qquad
 p_n(3,1)=\frac{n-2}{2n-1}.
\]
The first probability exceeds $1/2$ and the second is smaller than
$1/2$. Longer initial runs have smaller probability. For $n=2$ the two
paths $UUDD$ and $UDUD$ give opposite orders for the only incomparable pair.

The first formula also follows from Olson and Sagan~\cite[Lemma~3.7]{OS}.
The second gives $|2p_n(3,1)-1|=3/(2n-1)$, as computed by Ekhad and
Zeilberger~\cite[\S8]{EZ}. Thus $i=3$ is an exception to the observation
in \cite[\S1.5, p.~6]{Large} that the bias against $(2,1)$ stays
bounded away from zero for every $(1,i)$. Indeed, for fixed $i$ the
limiting probability is $(i+1)/2^i$ by \eqref{fac}, in agreement with
\cite[Theorem~4.7]{JS}. This equals $1/2$ only for $i=3$.

It remains to consider $2\le j\le7$. Write
\[
 A_n=\sum_{d=0}^{j-1} B(t,t-2d)B(2n-t,t-2d),\qquad F_n=2A_n-C_n ,
\]
so $F_n/C_n=2p_n(t,j)-1$. By the proof of Lemma~\ref{cut},
\[
 \ell(t,j):=2^t\lim_{n\to\infty}(2p_n(t,j)-1)
 =2\sum_{d=0}^{j-1}(t-2d+1)B(t,t-2d)-2^t .
\]
For fixed $j$ the limiting probability is nonincreasing in $t$, since
it is the probability of at most $j-1$ down steps by time $t$ in the
same walk $Z$. Thus if $\ell(c,j)\le0$, strict increase in $n$ excludes
ties for every $t\ge c$, even when the limit at $c$ is exactly $1/2$.

The following values are obtained by substitution in the two preceding
formulas. Starting at $t=2j$, the last column gives consecutive values
of $F_t$ that are positive. Each excludes a tie for all $n\ge t$.
\begin{center}
\begin{tabular}{@{}rrrl@{}}
\toprule
$j$&$c$&$\ell(c,j)$&Positive values of $F_t$ starting at $t=2j$\\
\midrule
2&6&0&6\\
3&9&$-40$&82, 37\\
4&12&$-700$&1038, 1334\\
5&14&$-490$&13268, 23938\\
6&17&$-19208$&173164, 374818, 302356\\
7&19&$-23520$&2306358, 5605045, 7710622\\
\bottomrule
\end{tabular}
\end{center}
For each remaining $2j\le t<c$, the next table gives an integer $N$
and the signed numerators $b_{N-1},b_N$ of $F_{N-1}/C_{N-1},F_N/C_N$
in lowest terms. To check the entries using small products, let $S$ denote
the sum in \eqref{key}. Then $b_n$ is the numerator of $1-S/(2^{a-1}Q)$
in lowest terms. For instance, when $(j,t)=(2,5)$ we have
$F_6=-8$ and $F_7=9$, giving $b_6=-2$ and $b_7=3$.
\begin{center}
\begin{tabular}{@{}rrrrr@{\qquad\qquad}rrrrr@{}}
\toprule
$j$&$t$&$N$&$b_{N-1}$&$b_N$&$j$&$t$&$N$&$b_{N-1}$&$b_N$\\
\midrule
2&5&7&$-2$&3       &5&13&28&$-24883$&2369\\
3&8&17&$-481$&5    &6&15&23&$-7979$&3413\\
4&10&13&$-293$&251 &6&16&86&$-1975297039$&29034325\\
4&11&53&$-36591$&698&7&17&21&$-6227$&23979\\
5&12&13&$-1627$&701&7&18&47&$-2664238$&5152099\\
\bottomrule
\end{tabular}
\end{center}
In each case $N-1\ge t$ and $p_{N-1}(t,j)<1/2<p_N(t,j)$. By Lemma~\ref{cut}, no
integer $n\ge t$ gives equality. This proves Theorem~\ref{thm}.\hfill$\square$

\section{An elementary proof}\label{elem}

We now give a second proof of Theorem~\ref{thm}, starting from
Lemmas~\ref{cut} and~\ref{div}. It is independent of Section~\ref{short}.
The idea is to bound the entire product $M$.
First we bound its prime powers using the denominator in \eqref{key}.
Then we exploit an additional common divisor of the ballot numbers
in the same sum. This second step reduces the argument of a least common
multiple from about $2j$ to about $j$, which will suffice to bound $j$.

For a positive integer $v$ let $\Lambda(v)=\operatorname{lcm}(1,\ldots,v)$.
Write $v_p(b)$ for the exponent of the prime $p$ in $b$. We use
$v_p(b!)=\sum_{r\ge1}\lfloor b/p^r\rfloor$, obtained by counting
multiples of each power of $p$.

\begin{lemma}\label{lcm}
At a tie we have
\begin{equation}\label{U}
 M\mid U_m,\qquad U_m=m!\,\Lambda(2m+1).
\end{equation}
If in addition $n<33j$, then
\begin{equation}\label{improved}
 M\mid m!\,\Lambda(t-j+1)\,\Lambda(66)\,(t+1).
\end{equation}
\end{lemma}

\begin{proof}
For an odd prime $p$ put $e=\lfloor\log_p(2m+1)\rfloor$.
A factor of $M$ and a factor of $Q$ cannot both be divisible by
$p^{e+1}$, by the nonzero difference $2k+1-2r$ in Lemma~\ref{div}.
Hence one of the two products contains no factor divisible by $p^{e+1}$.
Its factors form a progression of length at most $m$ and step $1$ or
$2$, so at most $\lceil m/p^r\rceil$ factors are divisible by $p^r$.
Since $M\mid 2^{a-1}Q$, this gives
\[
 v_p(M)=\min\{v_p(M),v_p(Q)\}
 \le\sum_{r=1}^e\left\lceil\frac m{p^r}\right\rceil
 \le v_p(m!)+e .
\]
For $p=2$ we have $v_2(M)\le a-1\le m$. Writing $m$ in binary in the
factorial formula gives $v_2(m!)=m-s_2(m)$, where $s_2(m)$ counts its
ones. The number of digits is $\lfloor\log_2 m\rfloor+1
=\lfloor\log_2(2m+1)\rfloor$, so
$v_2(U_m)\ge m$. This proves \eqref{U}.

Now suppose $n<33j$. Put $y=t-j+1\ge m+1$. For each prime $p$, at
most one power $p^e$ lies in $(y,2m+1]$, since $2y>2m+1$. Thus passing
from $\Lambda(2m+1)$ to $\Lambda(y)$ loses at most one factor $p$.
For $p\le66$ this loss is covered by $\Lambda(66)$, and if $p^e=t+1$
it is covered by $t+1$.

It remains to consider $p>66$ with $y<p^e\le t$. For $j\le d\le m$,
the four integers $d,t-d,d-1,t-d+1$ are at most $y$. Also
$p^e\le t<2p^e$. In each of
$\binom td$ and $\binom t{d-1}$ the power $p^e$ therefore contributes
one to the factorial formula for the valuation, and every other power
contributes a nonnegative amount. Hence $p\mid B(t,t-2d)$ for every
term of \eqref{key}. At a tie this gives $pM\mid 2^{a-1}Q$.
Since $p^{e+1}>66j>2n$, no factor of $Q$ is divisible by $p^{e+1}$.
The preceding progression bound applied to $Q$ gives
\[
 v_p(M)\le v_p(Q)-1\le v_p(m!)+e-1
             =v_p(m!)+v_p(\Lambda(y)).
\]
This proves \eqref{improved}.
\end{proof}

\begin{lemma}\label{lambda}
For every integer $v\ge1$, $\Lambda(v)\le 2^{9v/5}$.
\end{lemma}
\begin{proof}
We use the factorial combination in Nagura's proof of Lemma~2
\cite[p.~179]{Nagura}, a variant of Chebyshev's method~\cite[\S III]{Cheb}.
For every positive integer $k$ we have
\[
 \frac{\Lambda(6k)}{\Lambda(k)}\mid R_k,\qquad
 R_k:=\frac{(6k)!}{(3k)!(2k)!\,k!}\le432^k .
\]
Indeed, for each prime power $q$ put $b=\lfloor6k/q\rfloor$. Its
contribution to the valuation of the multinomial coefficient is
$b-\lfloor b/2\rfloor-\lfloor b/3\rfloor-\lfloor b/6\rfloor$.
This is nonnegative and is at least one for $1\le b\le5$, covering
every $k<q\le6k$. For the upper bound take the term with exponents
$3k,2k,k$ in $(1/2+1/3+1/6)^{6k}=1$.

For $1\le v\le216$ the inequality follows by successive least common
multiples, as checked in the appendix. Otherwise set $k=\lceil v/6\rceil
\ge37$. We have $432^k\le2^{9k-9}$ since this holds at $37$ and
$432<2^9$. By induction,
\[
 \Lambda(v)\le\Lambda(k)432^k
 \le2^{9k/5+9k-9}=2^{9(6k-5)/5}\le2^{9v/5}.\qedhere
\]
\end{proof}

\subsection{Bounding the column and the rectangle}

Suppose there is a tie. Put $\rho=\sqrt{3/j}$. By Lemma~\ref{cut},
\[
 j\le m\le j(1+\rho),\qquad t-j+1\le j(1+2\rho)+1.
\]
In particular $m!\le j!(2j)^{\rho j}$ since $t<4j$.
Combining $(n-j+2)^j\le M$ with \eqref{U}, Lemma~\ref{lambda} and
$j!\le j^j$ gives
\begin{equation}\label{size}
 \log_2\frac{n-j+2}{j}
 \le \rho\log_2(2j)+\frac95\left(2+2\rho+\frac1j\right).
\end{equation}
For $j\ge512$ the right side is less than $5$. Indeed,
$(\log_2(2j))/\sqrt j$ decreases on this range, and at $j=512$ we have
$\rho<2/25$ and $\log_2(2j)=10$. Thus $n<33j$ and we may use
\eqref{improved}.

We claim $j<65536$. Otherwise, since $n\ge2j$, the largest term of
the binomial expansion of $4^j$ gives
\[
 \frac{4^j}{2j+1}\le\binom{2j}j\le\binom{n+1}j
 =\frac{M}{j!}\le (2j)^{\rho j}\,2^{(9/5)(j(1+2\rho)+67)}(t+1).
\]
Using $t+1\le4j$ and $2j+1\le4j$ yields
\[
 2\le \rho\log_2(2j)
  +\frac95\left(1+2\rho+\frac{67}{j}\right)
  +\frac{2\log_2(4j)}{j}.
\]
Again each term on the right is nonincreasing for $j\ge65536$.
At $j=65536=2^{16}$ we have $\rho<1/128$, so the right side is at most
\[
 \frac{17}{128}+\frac95\left(1+\frac{2}{128}+\frac{67}{65536}\right)
 +\frac{36}{65536}<2,
\]
a contradiction.

\subsection{The finite calculation}

For $512\le j<65536$ we have $1024\le n<33\cdot65536$.
A sieve over this range gives a prime $p\le n$ with $n-p<256$.
Then $p>n-j+1$ and $p>3n/4>2n/3$, contrary to Lemma~\ref{div}.

For $1\le j<512$, set
\[
 T_j=2j+\lfloor\sqrt{12j-9}\rfloor,\qquad m_j=\lfloor T_j/2\rfloor.
\]
Lemma~\ref{cut} implies $t\le T_j$. Since $U_m$ divides $U_{m_j}$,
we must have $(n-j+2)^j\le U_{m_j}$. The reverse strict inequality
holds at $n=4096$ for every such $j$, so $2j\le n<4096$ suffices.

For each $j$, test increasing $n$ until the size bound fails.
Discard $(n,j)$ if the largest prime at most $n$ lies in the forbidden
interval of Lemma~\ref{div}. This leaves $443$ pairs $(n,j)$. For each pair, test
$M\mid 2^{a-1}Q$ for $2j\le t\le\min\{n,T_j\}$. The following table lists all
survivors. Summing \eqref{mass} over $u\ge h$ and multiplying by $C_n$
gives the number $A_n$ of tableaux in which the top cell comes first.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$&$t$&$j$&$i$&$A_n$&$C_n$\\
\midrule
2&2&1&2&1&2\\
5&3&1&3&14&42\\
6&6&2&5&26&132\\
15&11&3&9&762603&9694845\\
20&6&2&5&2783951280&6564120420\\
20&7&2&6&1692205680&6564120420\\
21&10&3&8&5190754080&24466267020\\
21&11&3&9&2911114830&24466267020\\
\bottomrule
\end{tabular}
\end{center}
Only the first row has $2A_n=C_n$. This completes the elementary proof
of Theorem~\ref{thm}.\hfill$\square$

\paragraph{Independent count.}
One can check the entries of all three tables by filling the rows
directly. Let $f(a,b)$ count partial fillings with $a$ cells in the
top row and $b$ in the bottom row, using the integers $1,\ldots,a+b$.
Set $f(0,0)=1$ and take $f=0$ outside $0\le b\le a\le n$. According
to the row containing the last entry, every other state satisfies
\[
 f(a,b)=f(a-1,b)+f(a,b-1).
\]
This gives $f(n,n)=C_n$. To obtain $A_n$, also set $f(a,b)=0$ whenever
$a<i$ and $b\ge j$. A filling visits such a state exactly when the
bottom cell comes first. This recurrence independently reproduces all
finite counts used in the tables. For the limiting column of the first
table, the unrestricted recurrence gives $B(t,t-2d)=f(t-d,d)$.

\clearpage
\appendix
\section{Verification of the finite calculation}

The following Python code uses integer arithmetic throughout. The sieve
crosses out multiples of each prime starting at its square, so every
composite is removed by its least prime divisor. In the loop over $n$,
$p$ is the largest prime at most $n$. The function \texttt{B(s,d)}
returns $B(s,s-2d)$. After reversal and sign change, the
suffix has $n-t+d$ down steps.

Run with Python 3.10 or later and assertions enabled. The first output
line is \texttt{443 8}, followed by the eight rows of the table.
{\fontsize{9.5}{11}\selectfont
\begin{verbatim}
from math import comb, factorial, isqrt, lcm, prod
L = 1
for y in range(1, 217):
    L = lcm(L, y)
    assert L**5 <= 2**(9*y)

limit = 33 * 65536
prime = [False, False] + [True]*(limit-1)
for p in range(2, isqrt(limit)+1):
    if prime[p]:
        for k in range(p*p, limit+1, p):
            prime[k] = False
prev = [0, 0]
for n in range(2, limit+1):
    if prime[n]:
        p = n
    if n >= 1024:
        assert n-p < 256
    if n < 4096:
        prev.append(p)

def B(s, d):  # d down steps
    return comb(s, d) - (comb(s, d-1) if d else 0)

R = []
pairs = 0
for j in range(1, 512):
    T = 2*j + isqrt(12*j-9)
    m = T//2
    U = factorial(m)*lcm(*range(1, 2*m+2))
    assert (4096-j+2)**j > U
    for n in range(2*j, 4096):
        if (n-j+2)**j > U:
            break
        p = prev[n]
        if p > n-j+1 and 3*p > 2*n:
            continue
        pairs += 1
        M = prod(range(n-j+2, n+2))
        for t in range(2*j, min(n, T)+1):
            D = 2**((t+1)//2-1)*prod(range(2*n-1, 2*n-t, -2))
            if D % M == 0:
                A = sum(B(t,d)*B(2*n-t,n-t+d) for d in range(j))
                R.append((n,t,j,t-j+1,A,comb(2*n,n)//(n+1)))
print(pairs, len(R))
for row in sorted(R):
    print(row)
assert [r for r in R if 2*r[4] == r[5]] == [(2,2,1,2,1,2)]
\end{verbatim}
}
\end{document}